\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{fourier}
\usepackage{microtype}
\usepackage{xcolor}
\definecolor{linkblue}{HTML}{213F60}
\definecolor{citegreen}{HTML}{29533E}
\definecolor{urlteal}{HTML}{254B57}
\usepackage[pdfusetitle,colorlinks=true,linkcolor=linkblue,citecolor=citegreen,
            urlcolor=urlteal]{hyperref}
\newcommand{\localeq}[1]{\textup{(\ref*{#1})}}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem*{corollary}{Corollary}
\title{The sharp bound for sum-intersecting families}
\author{Michael Bilenko}
\date{}

\begin{document}
\maketitle

\begin{abstract}
Let $J$ be any finite set of positive integers. Suppose that the intersection of any two
members of $F\subseteq 2^J$, including a member with itself, contains a solution of $x+y=z$,
allowing $x=y$. We prove that $4|F|\le 2^{|J|}$, as conjectured for intervals by Berger and
Mani. If $J$ contains a doubling pair $\{i,2i\}$, equality holds precisely for the
doubling stars, each consisting of all subsets of $J$ containing a fixed such pair.
Otherwise the inequality is strict. The proof uses induction for two nested families,
with a term measuring overlap under complementation. A stability estimate on the labels
prime to three identifies a common doubling pair when the projection bound is nearly tight.
The upper bound is formalized in Lean~4.
\end{abstract}

\section{A nested inequality}\label{sec:nested}

A family $F\subseteq 2^J$ is \textbf{sum-intersecting} if every intersection $a\cap b$ with
$a,b\in F$ contains $x,y,z$ satisfying $x+y=z$. We allow both $a=b$ and $x=y$. For example, if
$J$ contains $i$ and $2i$, the family of all subsets containing both labels is
sum-intersecting and has density $1/4$. We call this family a \textbf{doubling star}.

For $J=[n]=\{1,\ldots,n\}$, Berger and Mani~\cite[Conjecture 1.2 and Theorem 1.3]{BM}
conjectured that this example is optimal and proved the upper bound $.32$ on the density.
We prove their conjecture and show that equality holds precisely for doubling stars.
We work throughout with arbitrary finite sets $J$ of positive integers. The density bound
alone extends immediately from $[n]$ to any $J\subseteq[n]$, since allowing the coordinates
outside $J$ to vary freely preserves both density and the sum-intersecting property.

Berger and Mani~\cite[Definition 2.1 and Lemma 2.2]{BM} use a random sum-free set in a
linear programming bound. For each $S\subseteq[n]$, their constraints involve the probability
that this set misses $S$ and the probability that it meets $S$ in exactly one element.
We use the same sum-free sets, which we call masks, to prove an inequality for two nested
families. We require only that no mask contain the intersection of a member of one
family with a member of the other.

Use uniform probability $\mu$ on each cube $2^J$, identifying sets with their bit strings. For
a family $F$ write $F^c=2^J\setminus F$ and $\bar F=\{J\setminus A:A\in F\}$. An up-set
contains every superset in the cube of each of its members. For irrational $\theta$ modulo one
define the mask
\[
 M_J(\theta)=\{j\in J:1/3<\{j\theta\}<2/3\},
\]
where braces inside the inequalities mean fractional part. Irrational parameters avoid all
endpoints and have full measure. On a finite ground set the same collection of masks is
obtained by taking rational parameters and the half-open interval $[1/3,2/3)$. Indeed, a small
positive perturbation of any rational parameter preserves every half-open membership, since
the labels are positive. Conversely, sufficiently close rational approximations preserve the
memberships at any irrational parameter. Each mask is sum-free, since the sum modulo one of
two numbers in the open middle third lies outside it.

Call $A,B\subseteq2^J$ \textbf{cross} if $a\cap b\not\subseteq M_J(\theta)$ for every $a\in
A,b\in B$ and every such $\theta$. In particular, a string in $A$ and a string in $\bar B$
cannot agree off any mask, since that would put the original intersection inside the mask.
Passing to the upward closures of both families preserves the cross condition.

Our induction uses an observation of Shakan~\cite[proof of Lemma 2]{S}. The masks at
$\theta,\theta+1/3,\theta+2/3$ agree on the multiples of three and partition the remaining
labels. This lets us fix the coordinates divisible by three, compare the resulting sections,
and apply the nested inequality on the multiples of three alone.

\begin{theorem}\label{thm:nested}
Suppose $A\subseteq B\subseteq 2^J$ are cross. With $U=B^c$ we have
\[
 7\mu(A)\le \mu(U)+2\mu(U\cap\bar U). \tag{I}\label{eq:nested}
\]
\end{theorem}

\begin{corollary}[Berger--Mani conjecture]\phantomsection\label{cor:quarter}
Suppose $F\subseteq 2^J$ and for all $a,b\in F$, including $a=b$, there exist $x,y,z\in a\cap
b$ with $x+y=z$. Then $4|F|\le 2^{|J|}$.
\end{corollary}

\noindent\emph{Proof.} Take $A=B=F$ in \localeq{eq:nested}, which is allowed since the masks are sum-free. No
complementary pair belongs to $F$, so $\mu(U\cap\bar U)=1-2\mu(F)$. Thus $7\mu(F)\le
3-5\mu(F)$. Equality is possible whenever $J$ contains $i,2i$, by taking all sets containing
these two labels. In particular the stated bound for $J=\{1,\ldots,n\}$ is sharp for every
$n\ge2$.\qed

The reason for using two families is that fixing coordinates on opposite sides of a
complementary pair gives cross conditions between different sections. The overlap term records
the mass omitted on both sides. When $A=B$ its value is determined by the density, as in the
proof of the corollary.

What makes the induction work is a distinction between two kinds of information about
sections. Three translates of one mask give a bound on the possible densities of neighboring
sections. For complementary sections we can also vary the mask itself. The extra information
is decisive when both densities are close to $1/4$. We will show that in this regime either
the elementary projection bound has a quantitative slack, or both families are close to the
same doubling star. In the latter case the star restricts the neighboring sections more than
the densities alone would suggest.

\subsection*{The section lemma}

Suppose $L$ consists of labels prime to three. A section will mean a pair $F\subseteq G$ of
up-sets on $L$, with measures $(a,b)$. A second section $F'\subseteq G'$ will have measures
$(c,d)$. We use two relations between sections.

\begin{itemize}
\item They are \textbf{linked} if there is a partition of $L$ into three classes, possibly
empty, such that no intersection from $F,G'$ or from $F',G$ is contained in any single class.
\item They \textbf{cross} if $F,G'$ are cross and $F',G$ are cross on $L$.
\end{itemize}

The relations can include a section paired with itself. Define
\[
 Z(a,b,c,d)=7(a+c)+b+d-2-4\max(1-b-d,2\sqrt{ac}).
\]

\begin{lemma}\label{lem:sections}
To every section one can assign numbers $w,m\in[0,1]$ with $wm=0$, independently of the second
section, so that the following hold, writing $w',m'$ for the second assignment.
\[
 w'\le m \qquad\text{for linked sections}, \tag{L}\label{eq:link}
\]
\[
 Z(a,b,c,d)\le 7(w+w')-m-m'-4\min(m,m')
 \quad\text{for sections that cross}. \tag{C}\label{eq:cross}
\]
\end{lemma}

The coefficient $7$ in \localeq{eq:nested} and the overlap coefficient $2$ give the desired $1/4$ on the
diagonal. They also determine the coefficients in \localeq{eq:cross}, as the following calculation shows.
Sections~\ref{sec:linked}--\ref{sec:alternatives} give the estimates used in
Sections~\ref{sec:weights} and~\ref{sec:comparisons} to prove \localeq{eq:link} and \localeq{eq:cross}.
Section~\ref{sec:equality} traces equality through the induction to prove Theorem~\ref{thm:equality}.
Section~\ref{sec:formal} describes the Lean formalization.

\subsection*{Proof of Theorem~\ref{thm:nested} from Lemma~\ref{lem:sections}}

We use induction on $|J|$. For $J=\varnothing$ the hypotheses force $A$ empty. In general we
may take upward closures, since this increases the left side of \eqref{eq:nested} and decreases its right
side, in the weak sense. For nonempty $J$, divide out the largest common power of three. This
relabeling preserves the set of masks because multiplication by that power maps the irrational
points of the circle onto themselves. Thus $L=\{i\in J:3\nmid i\}$ is nonempty. Put
$K=J\setminus L$.

For each $r\subseteq K$ take the section
\[
 A_r=\{x\subseteq L:r\cup x\in A\},\qquad
 B_r=\{x\subseteq L:r\cup x\in B\}.
\]
Assign it $w_r,m_r$ by Lemma~\ref{lem:sections}. If $r\cap s\subseteq M_K(\theta)$, the three masks at
$\theta,\theta+1/3,\theta+2/3$ coincide on $K$ and partition $L$ on restriction to $L$. The
original cross condition therefore links the sections at $r,s$. Applying \eqref{eq:link} to these
two sections gives \mbox{$w_s\le m_r$}.

For each $0\le t\le1$ the families $\{s:w_s>t\}$ and $\{r:m_r\le t\}$ on $K$ are nested by
$w_rm_r=0$, and cross by the last inequality. Apply the induction hypothesis and integrate in
$t$. With $r^*=K\setminus r$ we obtain
\[
 7\mathbb E_r w_r
 \le \mathbb E_r m_r+2\mathbb E_r\min(m_r,m_{r^*}). \tag{H}\label{eq:levels}
\]
Here the complement of the second level set uses $m_r>t$, so its overlap with its reflected
family integrates to exactly the minimum.

The sections at $r,r^*$ cross on $L$, since the fixed parts have empty intersection. Denote
their measures by $(a,b),(c,d)$ as in the lemma. We claim
\[
 \mu(B_r^c\cap\overline{B_{r^*}^c})\ \ge\ \max(1-b-d,2\sqrt{ac}). \tag{R}\label{eq:overlap}
\]
The first bound is the union bound. For the second, write $L=X\sqcup Y$ according to residues
$1,2$ modulo three. Each of $X,Y$ is contained in a mask, using points sufficiently close to
$1/3$ on opposite sides. Hence the projections of $A_r$ and $\overline{B_{r^*}}$ on each axis
are disjoint, since agreement on that axis would leave differences only in the other. The same
holds for $\overline{A_{r^*}}$ and $B_r$.

Let $R,S$ be the projections of $A_r$ onto the two axes and $R',S'$ those of
$\overline{A_{r^*}}$. The two rectangles $R\times S'$ and $R'\times S$ are disjoint by
nesting. In $R\times S'$ the first coordinate excludes $\overline{B_{r^*}}$ and the second
excludes $B_r$. The roles reverse in $R'\times S$, so both rectangles lie in the intersection
on the left of \localeq{eq:overlap}. Their measures sum to at least
$2\sqrt{\mu(R)\mu(S)\mu(R')\mu(S')}\ge2\sqrt{ac}$. This proves \localeq{eq:overlap}.

Now add the contributions of $r,r^*$ to the left side of \localeq{eq:nested} minus its right side. The two
overlap measures coincide by reflection, so \localeq{eq:overlap} bounds the sum by $Z(a,b,c,d)$. Apply \eqref{eq:cross} and
average over $r$. The result is at most zero by \eqref{eq:levels}. The averaging counts each contribution
twice, including when $K$ is empty. This proves Theorem~\ref{thm:nested} from Lemma~\ref{lem:sections}.\qed

\section{Bounds for linked sections}\label{sec:linked}

Let
\[
 P(x)=1-3x^{2/3}+2x,\quad
 \Phi(x)=\max(P(x),P^{-1}(x)),\qquad
 g_0(x)=(1-\sqrt{x})^2,\qquad 0\le x\le1.
\]
The function $P$ is a decreasing convex bijection of the unit interval. Its inverse is also
decreasing and convex. The condition $y\le\Phi(x)$ means $y\le P(x)$ or $x\le P(y)$, so $\Phi$
is a decreasing convex involution. We have $\Phi\ge P\ge g_0$, by $2\sqrt x+x\ge3x^{2/3}$.

\begin{lemma}\label{lem:linked}
Suppose $V,W$ are families on a ground set partitioned into three classes and no intersection
from $V,W$ is contained in one class. Then $\mu(W)\le\Phi(\mu(V))$.
\end{lemma}

\noindent\emph{Proof.} Regard a string as a triple of letters, each letter specifying the
subset in one class. Every word of $V$ differs from every word of $\bar W$ in at least two
positions. Fix total orders on the three alphabets. In each direction replace every parallel
fiber of $V$ by a final segment of the same size, and of $\bar W$ by an initial segment of the
same size. The condition is preserved. Indeed, if the other two letters coincide, one of the
fibers must be empty. If just one of the other letters differs, the two fibers must be
disjoint and remain so. The remaining pairs are unrestricted. Orders already imposed in the
other directions persist because nested fibers become nested segments.

We can now reduce each alphabet to at most two letters. With the independent laws of the other
two letters fixed, vary the law on this alphabet, keeping the probability of $V$ fixed and
maximizing that of the compressed $\bar W$. These probabilities are linear in the law. An
extreme maximizer has support at most two, by the normalization and the one prescribed
probability. Equivalently, on three positive entries one can perturb in both directions
preserving the two equations, moving to a boundary without decreasing the objective. Do this
successively for the three alphabets. A one-letter alphabet can be duplicated as a dummy bit.

We have an up-set and a down-set on three independent, possibly biased, bits. Let their
probabilities be $v,w$. Empty families are immediate. If the up-set consists just of $111$ and
the one-bit probabilities are $x_1,x_2,x_3$, the down-set contains only words of weight at
most one. Thus
\[
 w\le1-\sum_{i<j}x_ix_j+2v\le1-3v^{2/3}+2v=P(v).
\]
The reflected case gives $v\le P(w)$. In every remaining case there is a word of weight two in
the up-set and one of weight one in the down-set. They must be complementary, by the distance
restriction. This also precludes a second word of either of those weights on the respective
sides. Thus the up-set requires two specified bits to equal one and the down-set requires both
to equal zero. Cauchy--Schwarz gives $\sqrt v+\sqrt w\le1$, which suffices since $g_0\le\Phi$.
The reductions kept $v=\mu(V)$ and only increased $w$ from $\mu(W)$.\qed

For the next bound we adapt a proof of Shearer's inequality~\cite{CGFS} to entropy deficits.
We follow the chain-rule argument of Llewellyn and Radhakrishnan described
in~\cite[Sections 3.2 and 6]{Rad}.

\textbf{Projection inequality.}
For a set of density $s$ in a cube and a random set of
retained coordinates with individual inclusion probabilities at most $\alpha\in(0,1]$, the
expected density of its projection is at least $s^\alpha$. For $s>0$, let $Z$ be uniform on
the set, and let $H$ denote entropy in bits. For fixed retained coordinates $I$, the log base
two of the projection density is at least
\[
 H(Z_I)-|I|\ \ge\ \sum_{i\in I}\big(H(Z_i\mid Z_{<i})-1\big).
\]
The chain rule and conditioning give the second inequality in any fixed ordering. All summands
are nonpositive, and over all coordinates they sum to $\log_2 s$. Thus the expected log
density is at least $\alpha\log_2 s$. Jensen's inequality gives the assertion. The zero case
is immediate.

For a doubling edge $I=\{i,2i\}\subseteq L$, put $Q_I=\{x:I\subseteq x\}$ and
\[
 h(V)=\min_I\mu(Q_I\setminus V),
 \qquad J_0(h)=1/4+2h+2h^{3/2}.
\]
Use $h(V)=1/4$ if there is no edge. Notice $J_0(1/4)=1$.

\begin{lemma}\label{lem:star}
On a finite set of positive labels, under the hypotheses of Lemma~\ref{lem:linked}, one also has $\mu(W)\le J_0(h(V))$.
\end{lemma}

\noindent\emph{Proof.} Fix an edge attaining $h=h(V)$, the case of no edge being immediate.
The section of $V$ with both bits present has density $1-4h$ on the remaining labels. For each
of the two sections of $W$ with just one of these bits present, its reflection on the
remaining labels is disjoint from this section of $V$. Otherwise an intersection would be
contained in a singleton. Thus each has density at most $4h$.

For the section of $W$ with neither bit present, reflect it on the remaining labels and
project off each of the three classes in turn. Each projection has density at most $4h$, by
disjointness from the corresponding projection of the specified section of $V$. Deleting a
uniformly chosen class retains each coordinate with probability $2/3$. The
projection inequality therefore bounds the density of the section
by $(4h)^{3/2}$. Averaging the four
estimates, using $1$ for the remaining section, gives the claim.\qed

\section{Stability on the labels prime to three}\label{sec:stability}

Here we sharpen the elementary projection bound. All terminating decimals denote exact rationals.

Let $L$ be a finite set of positive integers prime to $3$, partitioned as $X,Y$ by residues
$1,2$ respectively. Let $F,G$ be cross up-sets on $L$ in the sense of Section~\ref{sec:nested}. Write $f,g$
for their measures. Write $R,S$ for the projections of $F$ on $X,Y$ and $x,y$ for their
measures. Masks at points slightly to either side of $1/3$ contain $X$ and $Y$ respectively.
Consequently
\[
 F\subseteq R\times S,\qquad \bar G\subseteq R^c\times S^c.
\]
Thus $\sqrt f+\sqrt g\le1$ by Cauchy--Schwarz. Call the points of $(R\times S)\setminus F$ and
$(R^c\times S^c)\setminus\bar G$ \textbf{holes}. Their measures and total measure are
\[
 \delta_F=xy-f,\qquad
 \delta_G=(1-x)(1-y)-g,\qquad \delta=\delta_F+\delta_G .
\]
If both rectangles are full, the set of coordinates in which two points from opposite
rectangles differ cannot be covered by a mask. The next lemma makes this observation
quantitative.

The graph between $X$ and $Y$ with edges $\{i,2i\}$ is a disjoint union of paths. For each
vertex $i$, write $N(i)$ for its neighbor set.

\begin{lemma}[Stability]\label{lem:stability}
Suppose $g\le f\le .375$ and
\[
 (1-\sqrt g)^2-f < .14 f g. \tag{S}\label{eq:tight}
\]
Then $0\le\delta<.00875$ and there is an edge $D=\{i,j\}$, $i\in X$, $j\in Y$, such that
\[
 t=\mu(R\mathbin\triangle\{i\text{ present}\}),\qquad
 u=\mu(S\mathbin\triangle\{j\text{ present}\})
\]
satisfy $t+u\le4.3\delta$.
\end{lemma}

We prove this in steps. The first estimate uses the coordinates that can be changed
individually. The second resamples each of the three colors in turn. Parseval's identity
measures the overlap between the resulting changes.

\subsection*{Mask correlations}

For uniform $\theta$ modulo one, the three masks at $\theta,\theta+1/3,\theta+2/3$ partition
$L$ almost surely. Call the three parts colors. For distinct labels whose ratio in lowest
terms is $a/b$, the probability of the same color is
\begin{equation}\label{eq:color}
 \frac13+\frac{2\epsilon(a)\epsilon(b)}{3ab},
\end{equation}
where $\epsilon$ is $1$ on residue $1$ and $-1$ on residue $2$ modulo $3$. This is the
two-label formula of Shakan~\cite[Proposition 1]{S}, in the form of~\cite[Theorem 2.5]{BM}
multiplied by three. Each color has the same law by translation, and a given label lies in the
first mask with probability $1/3$. Thus \localeq{eq:color} is also the conditional probability of the second
label being in the first mask given that the first label belongs to it. To verify \localeq{eq:color}, remove
the common divisor by measure preservation. Write a uniform point as $(k+v)/(ab)$, with $k$
uniform among $0,\ldots,ab-1$ and $0<v<1$ uniform and independent. Given $v$, the events for
the two labels are independent by the Chinese remainder theorem. The number of residues $0\le
h<m$ for which $(h+v)/m$ is in the middle third equals
\[
 m/3+\epsilon(m)\big(\mathbf{1}_{(1/3,2/3)}(v)-1/3\big)
\]
off the endpoints, by splitting into the two residue classes of $m$. Multiply the two
conditional probabilities, integrate, and multiply by three.

Across the axes $ab\equiv2\pmod 3$. The probability is then zero for doubling edges, at least
$1/5$ otherwise, and at least $1/4$ except for edges and ratios $5$ or $1/5$.

\subsection*{A bound from single-coordinate changes}

We use the standard Fourier expansion on the Boolean cube~\cite[Chapter 1]{O}. Take the
uniform Walsh basis $\chi_D(z)=\prod_{i\in D}(2z_i-1)$ on bits $z_i$. For a family $R$ we use
the same letter for its indicator, with $\widehat R(D)=\mathbb E[R(z)\chi_D(z)]$. Write
$m_D=\widehat R(D)^2$, $n_E=\widehat S(E)^2$ for indicators, and
\[
 U=x(1-x)=\sum_{D\ne\varnothing}m_D,\quad
 V=y(1-y)=\sum_{E\ne\varnothing}n_E,\quad
 p_i=\widehat R(\{i\}),\quad q_j=\widehat S(\{j\}).
\]
Since $R$ is increasing, $p_i$ is the probability that a uniform string belongs to $R$ and
leaves $R$ on deletion of $i$. The difference of the two sections in coordinate $i$ takes only
values $0,1$ and has mean $2p_i$. Its coefficients are $2\widehat R(D)$ on $D\setminus\{i\}$
for $D\ni i$. Thus
\begin{equation}\label{eq:walsh}
 \sum_{D\ni i}m_D=p_i/2,\qquad |\widehat R(D)|\le p_i\quad(i\in D),
\end{equation}
and analogously on $Y$.

We claim
\begin{equation}\label{eq:pivotal}
 \delta\ \ge\ .68 p_i\left(V-\sum_{\varnothing\ne E\subseteq N(i)} n_E\right),
\end{equation}
and symmetrically for $q_j$.

There is a distribution on masks containing $i$ which covers each coordinate of $Y\setminus
N(i)$ with probability at least $1/4$. Use the uniform law conditional on containing $i$ with
probability $9/10$. With probabilities $3/40,1/40$ respectively, use irrational parameters
sufficiently close to $55/(2i),55/(16i)$. Both masks contain $i$. The first also contains
whichever of $5i,i/5,11i,i/11$ belong to $L$, and the second contains whichever of $8i,i/8$
belong to $L$. Indeed the latter choice gives fractional parts near $7/16,1/2,55/128$
for $i,8i,i/8$, respectively, when present. In \eqref{eq:color} the products $ab$ for the nonneighbors
in question are $5,8,11$ or at least $14$. Thus for product $5$ or $11$ we get at least $.9/5+3/40$, for $8$
at least $.9/4+1/40$, and otherwise at least $.9\cdot2/7$, as required.

Pair each string counted by $p_i$ with the string after deletion of $i$. Fix also the bits of
$N(i)$, and let $r$ be the density of $S$ in this fiber. The section of $F$ at the first
string and the section of $\bar G$ at the second have densities $s\le r$ and $t'\le 1-r$ on
the remaining coordinates. Their projections off each of the masks in our distribution are
disjoint, as agreement outside the mask is forbidden.

For each coordinate still free on $Y$, the probability of retention outside the mask is at
most $3/4$. The projection inequality of Section~\ref{sec:linked} therefore gives
\[
 s^{3/4}+(t')^{3/4}\le1,
\]
since the two projection densities sum to at most one for every mask.

It follows that $1-s-t'\ge .68r(1-r)$. When both densities are at most $.5$, a sum greater
than $.83$ would give $s^{3/4}+(t')^{3/4}>.5^{3/4}+.33^{3/4}>1$ by concavity at fixed sum.
Thus $s+t'\le.83$, which suffices since $.68r(1-r)\le.17$.

If $z=\max(s,t')\ge.5$, the chord on $[.5,1]$ gives $1-z^{3/4}\le.82(1-z)$. Also by AM--GM,
\[
 (1-.68z)^3=(.16+.16+.68(1-z))^3
 \ge 27\cdot.16^2\cdot.68(1-z)\ge .82^4(1-z).
\]
Hence the smaller density is at most $(.82(1-z))^{4/3}\le(1-z)(1-.68z)$. The loss is at least
$.68z(1-z)\ge.68r(1-r)$, since $z\le\max(r,1-r)$.

Average the loss over the fixed neighbor bits. The function $r$ is the conditional expectation
of $S$ on those bits, so it retains exactly the Walsh coefficients indexed by subsets of
$N(i)$. Parseval gives
\[
 \mathbb E[r(1-r)]=y-\mathbb E[r^2]
 =V-\sum_{\varnothing\ne E\subseteq N(i)} n_E.
\]
The paired strings on $X$ are disjoint, and their first endpoints have total measure $p_i$.
Summing the losses therefore proves \localeq{eq:pivotal}.

\subsection*{Resampling a color}

For a fixed coloring let $z$ be a uniform string on $L$, and let $z'$ be an independent copy.
For each color $k$ let $z^{(k)}$ be obtained by replacing its bits of color $k$ by those of
$z'$. Use the same pair of strings for all three replacements. Write $D\sim k$ if $D$ contains
a label of color $k$, and put
\[
 r_k=\sum_{D\sim k}m_D,\qquad
 r_{kl}=\sum_{D\sim k,\,D\sim l}m_D\quad(k\ne l).
\]
Define $s_k,s_{kl}$ analogously for $S$. In this argument the indicators $R,S$ ignore the bits
outside their respective axes.

The probability that $R(z)=1$ and $R(z^{(k)})=0$ is $r_k$. Indeed, in $\mathbb
E[R(z)R(z^{(k)})]$ only equal Walsh indices avoiding color $k$ survive, so the expectation is
$x-r_k$. The probability that both replacements $k,l$ change membership in $R$ is
\begin{equation}\label{eq:resampling}
 \mathbb E[(R(z)-R(z^{(k)}))(R(z)-R(z^{(l)}))]=r_{kl}.
\end{equation}
The product is the indicator of the event. In the last term of its expansion only equal
indices avoiding both colors survive, which gives \localeq{eq:resampling} by inclusion-exclusion.

Let $H$ be the event that $z$ is a hole and $E_k$ the event that replacement $k$ changes
membership on both axes. Then
\[
 \Pr(H\cap E_k)\ge r_ks_k,\qquad
 \Pr(E_k\cap E_l)=r_{kl}s_{kl}\quad(k\ne l).
\]
For the first assertion, the transition from $R\times S$ to $R^c\times S^c$ has probability
$r_ks_k$ by independence. At least one endpoint must be a hole, since the endpoints agree off
a mask. Count transitions starting at a hole in the first rectangle directly. For the others,
swap the bits of color $k$ between $z$ and $z'$. This measure-preserving involution puts a
hole in the second rectangle at the start, disjoint from the first count. The second assertion
follows from \localeq{eq:resampling} and independence.

If $h$ of the events $E_k$ occur, then $2h\mathbf1_H-\binom h2\le3\mathbf1_H$ for $0\le
h\le3$. Taking expectations gives
\[
 3\delta\ge 2\sum_k r_ks_k-\sum_{k<l}r_{kl}s_{kl}.
\]
The coefficient of $m_Dn_E$ on the right is $2j-\binom j2$, where $j$ is the number of colors
meeting both $D$ and $E$. It is zero for $j=0$ and at least two otherwise. Averaging over the
coloring, with $\pi(D,E)$ the probability that the indices share a color, yields
\begin{equation}\label{eq:shared}
 3\delta\ge2\sum_{D,E}m_Dn_E\,\pi(D,E).
\end{equation}

\subsection*{Forcing a common doubling edge}

Write $s=(1-x)(1-y)$. The left side of \eqref{eq:tight} is exactly
\[
 (\sqrt{1-x}-\sqrt{1-y})^2+\delta_F+
 \delta_G\left(\frac{2}{\sqrt{s}+\sqrt g}-1\right).
\]
By the projection bound the left side of \localeq{eq:tight} is nonnegative, so \localeq{eq:tight} forces $g>0$. We have
$\sqrt s+\sqrt g\le\sqrt s+\sqrt{xy}\le1$. Thus $\delta<.14fg\le .14UV\le.00875$, and the
displayed squared difference is less than $.00875$. We have $x+y\ge1-\delta$ since $xy\ge g$,
and $xy=f+\delta_F<.38375$. In particular $x,y\in[.42,.68]$. Indeed $|x-y|^2\le
.00875\cdot2(2-x-y)$ gives the lower bound, while $y>.68$ would give
$x>1-(\sqrt{.32}+\sqrt{.00875})^2$ and $xy>.38375$, and similarly on interchange. Thus
$U,V\ge.2176$.

In particular both axes are nonempty. Let $p=\max_i p_i$, $q=\max_j q_j$. We claim
\begin{equation}\label{eq:coefficient}
 p>U/4,\qquad q>V/4.
\end{equation}
Suppose $q\le V/4$. Fix a nonempty $D$ and $i\in D$. Put $A=N(i)$ and let $B$ be $A$ together
with the labels in $Y$ in ratio $5$ or $1/5$ to $i$. Thus $|A|\le2$ and $|B|\le4$. For
nonempty $E$ we have $\pi(D,E)\ge1/4$ if $E\not\subseteq B$, and $\pi(D,E)\ge1/5$ if
$E\not\subseteq A$, by applying \eqref{eq:color} to $i$ and a single suitable member of $E$. By \eqref{eq:walsh} each
nonempty index has $n_E\le q^2$. Relative to the baseline $1/4$, each of the at most
three nonempty subsets of $A$ costs at most $q^2/4$. Each remaining nonempty subset
of $B$ costs at most $q^2/20$, and there are at most fifteen of them. Thus
\[
 \sum_E n_E\,\pi(D,E)
 \ge \frac V4-\frac{3q^2}4-\frac{15q^2}{20}
 \ge \frac{29}{128}V > .21V,
\]
since $q^2\le V^2/16\le V/64$ and $V>0$. Multiplying by $m_D$ and summing over
nonempty $D$ gives $3\delta\ge .42UV$ by \eqref{eq:shared}, a contradiction. Interchanging axes proves the
other half of \localeq{eq:coefficient}.

For $i$ attaining $p$, denote the neighbor sum in \eqref{eq:pivotal} by $V_i$. It is at most $3q^2$ by \localeq{eq:walsh}.
Whenever $p\ge cU$ for $c>0$, \localeq{eq:pivotal} gives
\[
 3q^2\ge V_i>(1-.14/(.68c))V .
\]
Starting with \eqref{eq:coefficient}, we can increase the common constant $c$ in $p\ge cU,\ q\ge cV$ successively
from $.25$ to $.47,.85,1$. For a step from $c$ to $c_1$ the check is $1-.14/(.68c)>3c_1^2/4$,
using $U,V\le1/4$ and applying the estimate in both directions. In particular $V_i>.79 V$.

We record a sharper upper bound on $V_i$. For the at most two neighbor bits (adding dummy bits
if necessary) write the conditional expectation of $S$ as $y+l z_1+r z_2+b z_1z_2$ in sign
variables, with $q\ge l\ge r\ge0$. Monotonicity and the range $[0,1]$ give
\[
 |b|\le r,\quad l+r\le1/2,\quad |b|\le1/2+|y-1/2|-l-r .
\]
Write $v=|y-1/2|$. The resulting bound on $V_i=l^2+r^2+b^2$ is at most
\[
 1/8+v^2+2(l-1/4)_+^2.
\]
Indeed $b^2\le v^2+2r(1/2-l-r)$. When $|b|>v$, multiply $|b|-v\le1/2-l-r$ by $|b|+v\le2r$. It
remains to bound $l^2+2r(1/2-l)-r^2$. This increases up to $r=1/2-l$, so take
$r=\min(l,1/2-l)$. For $l\le1/4$ this gives $l-2l^2\le1/8$, and otherwise it gives
$1/8+2(l-1/4)^2$. As $v\le.18$ and $V_i>.79 V$, this gives $l>.33$. Thus a neighbor $j$ of $i$
has $q_j>.33$. This $j$ is the unique maximizer, since for any other coordinate $k$ the same
two-bit bound gives $q_j+q_k\le.5$. In particular $q>.33$, and likewise $p>.33$.

Finally $t=.5-p$ and $u=.5-q$ are exactly the two disagreement probabilities of the
lemma. We
have $v\le u$ and $|x-.5|\le t$. The sharper bound gives $V-V_i\ge 1/8-2v^2-2(1/4-u)^2\ge
u-4u^2$, so
\[
 \delta\ge .68(.5-t)u(1-4u)
\]
and also the inequality with $t,u$ exchanged. Starting with $t,u\le.17$, these give
successively $t,u\le.05,.034,.032$ using $\delta<.00875$ and concavity of $u(1-4u)$ on each
interval.

We finish by counting the holes needed in the two directions together. Write $F_{ab},G_{ab}$
for the measures in the whole cube of holes in $R\times S$ and $R^c\times S^c$, respectively,
with the bits of $i,j$ equal to $a,b$. We claim
\[
 p u\le 2F_{10}+2G_{01}+F_{11}+G_{00}.
\]
Use the paired strings on $X$ from \eqref{eq:pivotal}, again fixing the bits of $N(i)$ on $Y$, including $j$.
In this fiber the probability $r$ that membership in $S$ differs from bit $j$ is at most
$4u\le.128$, since at most two bits were fixed. If $j$ is absent, the side of density $r$ is
$S$, and if present it is $S^c$. Denote the surviving densities on this side and the other by
$s\le r$ and $t'\le1-r$. As before we have $s^{3/4}+(t')^{3/4}\le1$. This implies $2s+t'\le1$,
since
\[
 s^{3/4}+(1-2s)^{3/4}\ge1\qquad (0\le s\le.128)
\]
by concavity and the two endpoint values (at $.128$ the terms exceed $.21$ and $.80$ by taking
fourth powers). Hence $2(r-s)+(1-r-t')\ge r$. A hole on the side of density $r$ has bits $10$
in the first rectangle (when $j$ is absent) or $01$ in the second (when $j$ is present). The
other holes used have bits $00$ in the second or $11$ in the first. Summing gives the claim.
The same argument on $Y$ gives
\[
 q t\le 2F_{01}+2G_{10}+F_{11}+G_{00}.
\]
Each hole has been counted at most twice. As $p,q\ge .468$, we obtain $t+u\le
2\delta/.468\le4.3\delta$. This~proves~Lemma~\ref{lem:stability}.\qed

\section{The alternatives for a cross pair}\label{sec:alternatives}

Consider any cross pair $V,W$ of up-sets on $L$, with measures $f,g$. We have $g\le g_0(f)$
and $f\le g_0(g)$ by the projection bound at the start of Section~\ref{sec:stability}. Temporarily order them so
that $f\ge g$. Call the pair \textbf{exceptional} if $f\le .375$ and \eqref{eq:tight} holds. Call it
\textbf{ordinary} otherwise. Both designations are symmetric in the original families.

For an ordinary pair the smaller measure satisfies
\begin{equation}\label{eq:ordinary}
 g\le T(f),\qquad
 T(x)=
 \begin{cases}
 T_0(x)=\left(\dfrac{1-x}{1+\sqrt{x+.14x(1-x)}}\right)^2,&x\le .375,\\
 g_0(x),&x>.375 .
 \end{cases}
\end{equation}
Indeed if $f\le .375$ then $g_0(g)\ge f(1+.14g)$. Solving the quadratic inequality in $\sqrt
g$ gives \localeq{eq:ordinary}.

For an exceptional pair restore the original order. There is a number $\delta\in[0,.00875]$
such that, writing $e=1/2-f-g$,
\begin{equation}\label{eq:exceptional}
\begin{aligned}
 .9\delta\le e\le .00875,\qquad &|f-g|\le 5.3\delta,\\
 h(V)\le 1.825\delta+(g-f)/4,\qquad
 &h(W)\le 1.825\delta+(f-g)/4 .
\end{aligned}
\end{equation}
In particular $f,g\in[.222,.270]$, and both missing measures are at most $3.15\delta$.

To verify this, take the order in Lemma~\ref{lem:stability} with $F=V,\ G=W$, write $\xi=x-.5,\ \zeta=y-.5$, and
use its edge. Then $|\xi|\le t$, $|\zeta|\le u$ and
\[
 e=\delta-2\xi\zeta\ge\delta-(t+u)^2/2
 \ge(1-4.3^2\cdot.00875/2)\delta\ge.9\delta .
\]
Also $e+2(\sqrt g-.5)^2=g_0(g)-f<.00875$ and $f-g=\xi+\zeta+\delta_G-\delta_F$. The strings
containing $i$ but missing from $R$ have measure $(t-\xi)/2$, and similarly on the other axis.
Intersecting each omission with the other required bit and adding the holes gives
\[
 \begin{aligned}
 h(V)&\le\delta_F+(t+u-\xi-\zeta)/4,\\
 h(W)&\le\delta_G+(t+u+\xi+\zeta)/4.
 \end{aligned}
\]
For the second bound use the rectangle for $\bar G$ and require both bits absent. Substituting
the formula for $f-g$ in the first bound gives
\[
 h(V)\le(3\delta_F+\delta_G+t+u+g-f)/4
 \le1.825\delta+(g-f)/4 .
\]
The other bound follows by the same substitution. The estimates are now symmetric. In
particular the smaller measure is at least $(.5-6.3\delta_{\max})/2$ and the larger at most
$(.5+4.4\delta_{\max})/2$, with $\delta_{\max}=.00875$.

\section{Assignment of the section weights}\label{sec:weights}

We give the weights in Lemma~\ref{lem:sections} explicitly. The idea is to give a section of large density a
positive weight $w$ and charge each of its linked neighbors at least that much in $m$. A bound
in terms of density alone would charge a doubling star for neighbors it cannot have. The
quantity $h$ from Lemma~\ref{lem:star} prevents this, and \eqref{eq:exceptional} controls the same charge near a star.

The starting point is $Z\le 7(a+c)+5(b+d)-6$. Under the condition $a+d\le b+T(b)$ of \eqref{eq:sum}, we have
\[
 7a+5d=2a+5(a+d)\le 7b+5T(b)-2(b-a).
\]
Compared with $a=b$, this bound drops by $2(b-a)$. We can therefore start with a weight $D(b)$
for equal densities and subtract $2(b-a)/7$. Inequality \eqref{eq:endpoints} below is the resulting condition
on $D$. A second bound on the weight limits the charge to a neighbor when $a$ is small.

Define $D$ by linear interpolation through the points
\[
 (0,0),\quad (.285,0),\quad (.315,.015),\quad (.35,.04),\quad
 (.45,.14),\quad (1,1).
\]
For $0\le x\le y\le1$ put
\[
 \ell(y)=
 \begin{cases}
 .35(1-y)&y\le .5,\\
 .25(1-y)&y>.5,
 \end{cases}
 \qquad
 H(x,y)=\left[\min\left(D(y)-\tfrac27(y-x),\ x-\ell(y)\right)\right]_+ .
\]
Here $[s]_+=\max(s,0)$. The successive slopes $0,1/2,5/7,1,86/55$ show that $D$ is convex and
nondecreasing. Its positive slopes are all at least $2/7$. Thus $H$ is nondecreasing in both
arguments, since $H=0$ for $y\le.285$ and $\ell$ is nonincreasing. In particular
$H(x,y)\le\min(x,D(y))$.

For an up-set $F$ let $\lambda(F)$ be the maximum density of a family $W$ satisfying the
hypothesis of Lemma~\ref{lem:linked} with $F$ for some three-class partition. This maximum exists by
finiteness, since the empty family qualifies. Lemmas~\ref{lem:linked} and~\ref{lem:star} give
\[
 \lambda(F)\le\min(\Phi(\mu(F)),J_0(h(F))).
\]
Enlarging $F$ can only restrict the admissible $W$, so $\lambda$ is nonincreasing under
inclusion. For a section $F\subseteq G$ of measures $a,b$, use the following rule.
\begin{equation}\label{eq:weights}
 \begin{array}{c|cc}
 & w & m\\ \hline
 a>\Phi(b)\quad\text{(strong)} & H(a,b)&0\\
 a\le\Phi(b)\quad\text{(weak)} &0&H(\lambda(G),\lambda(F))
 \end{array}
\end{equation}
In either case,
\[
 m\le M(a,b):=H(\Phi(b),\Phi(a)).
\]

To see why we need $\lambda$, take $F=G=F'=G'=Q_I$. All four densities are $1/4$,
so $Z=0$. Both sections are weak, and \eqref{eq:cross} therefore forces $m=m'=0$.
Yet for $t=\Phi(1/4)\ge P(1/4)>.285$ we have $D(t)>0$ and $\ell(t)<t$,
so the density bound $M(1/4,1/4)=H(t,t)$ is positive.
Here $h(Q_I)=0$, so Lemma~\ref{lem:star} gives $\lambda(Q_I)\le1/4$.
Thus $D(\lambda(Q_I))=0$ and the rule assigns exactly the required zero charge.

For linked sections, the definition of $\lambda$ gives $c\le\lambda(G)$ and $d\le\lambda(F)$.
If the first section is weak this gives \eqref{eq:link}. If it is strong, then $c\le\Phi(b)<a$ and
$d\le\Phi(a)<b$. The second section is weak since $c\le\Phi(b)\le\Phi(d)$, giving \localeq{eq:link} again.

It remains to prove \eqref{eq:cross}. The three translates of any irrational parameter link
any two sections that cross. Writing $(a,d)$ and $(b,c)$ for the two cross pairs of families,
we also have \eqref{eq:ordinary} or \eqref{eq:exceptional} for each pair.

\subsection*{A strong section}

Suppose $a>\Phi(b)$. Then $c<a$, $d<b$, $m=w'=0$ and $b>.27$ since $\Phi(.27)>.27$.
Assume $(b,c)$ is ordinary and either $(a,d)$ is ordinary or $b\ge .315$. We prove
\begin{equation}\label{eq:strong}
 Z+M(c,d)\le 7H(a,b).
\end{equation}

This suffices for \localeq{eq:cross} because $m'\le M(c,d)$. First observe that $c\le T(b)$, since $c<a\le
b$. We also have
\begin{equation}\label{eq:sum}
 a+d\le b+T(b).
\end{equation}
For an ordinary pair $(a,d)$ put $s=\max(a,d)\le b$. If $s\le .246$ then $a+d\le.492$.
Otherwise use $s+T(s)$. To see that both bounds suffice, the function $T_0$ is decreasing and
convex. Indeed the square root in its formula is increasing and concave, so the reciprocal of
the denominator is positive, decreasing and convex. Multiplication by $1-x$ and squaring
preserve these properties on the unit interval. Now $.246+T_0(.246)<.492$, $.27+T_0(.27)>.493$
and $.315+T_0(.315)>.5$, by squaring. Convexity shows that $x+T_0(x)$ increases for $x\ge
.27$, and on $[.246,.27]$ it is bounded by its value at $.27$. The jump of $T$ at $.375$ is
upwards and $x+g_0(x)$ increases thereafter. This proves \localeq{eq:sum}, also for an exceptional $(a,d)$
when $b\ge .315$, since then $a+d\le .5$.

Let $K(t)=\max(1,7t+D(\Phi(t)))$. It is convex since $D$ is convex nondecreasing and $\Phi$ is
convex. Since $K(0)=1$ is its minimum, it is nondecreasing. Using $Z\le 7(a+c)+5(b+d)-6$, \localeq{eq:sum}
and $M(c,d)\le D(\Phi(c))$, we get
\begin{equation}\label{eq:charge}
 Z+M(c,d)\le 2a+10b+5T(b)-6+K(T(b))
                 \le 7D(b)-2(b-a).
\end{equation}
The last step uses
\begin{equation}\label{eq:endpoints}
 12b-6+5T(b)+K(T(b))\le 7D(b)\qquad (.27\le b\le1).
\end{equation}
The left side is convex on each branch of $T$. Check at $.27$, at $.375$ with the larger right
limit, and at the five positive abscissae of $D$. The first table
in Section~\ref{sec:comparisons} gives these
seven comparisons. Since $D$ is linear between successive endpoints, this proves \localeq{eq:endpoints}.

We also need
\begin{equation}\label{eq:cutoff}
 Z+M(c,d)\le 7[a-\ell(b)]_+.
\end{equation}
We prove this in three ranges. In all of them $c\le g_0(b)$, $d\le g_0(a)$ and $a\ge c$.

\textbf{For $.27\le b\le.36$}, write $l=\ell(b)$. We have $a\ge\Phi(.36)>.2$, and $7x+5g_0(x)$
is increasing for $x\ge.2$. Thus $7\min(a,l)+5d\le7l+5g_0(l)$. As in \eqref{eq:charge} we obtain
\[
 Z+M(c,d)-7[a-l]_+
 \le 7l+5g_0(l)+5b-6+K(T_0(b))<0.
\]
The last expression is convex in $b$. At the two endpoints, respectively, use
$g_0(l)\le.245,.278$ and $T_0(b)\le.224,.155$. The values of $\Phi$ at these latter upper
bounds are at most $.343,.447$, as can be checked by the cubic tests
in Section~\ref{sec:comparisons}.

\textbf{For $.36\le b\le.5$}, set $x=\min(a,\ell(b))$. Here
\[
 .125\le x\le.35(1-b),\qquad c\le g_0(b)\le.16,\qquad d\le g_0(x)\le.418,
\]
using $\Phi(.5)=.125$. Since $\Phi(.418)>.16$ and $\Phi(.16)>.4$ we have
\[
 M(c,d)\le\Phi(d)-(1-\Phi(c))/4,
\]
the right side being nonnegative. Use the average of the two branches of $Z$ and replace $a$
by $x$ in the square root. This gives
\[
 Z+M(c,d)-7[a-\ell(b)]_+
 \le B(x,b)+7c-4\sqrt{xc}-(1-\Phi(c))/4,
\]
where
\[
 B(x,b)=7x+3b-4+K_3(g_0(x)),\qquad K_3(t)=\max(1,3t+\Phi(t)).
\]
Indeed $K_3$ is convex nondecreasing by the same argument as for $K$. For given $x,b$ the
bound is convex in $c$, so we need consider only $c=0$ and $c=g_0(b)$. Since $.085\le
g_0(b)\le.16$, the chord bound $\Phi(t)\le .8-2t$ on that interval (check its endpoints by the
cubic tests) gives the two upper bounds
\[
 B(x,b),\qquad B(x,b)+6.5g_0(b)-4\sqrt{xg_0(b)}-.05.
\]
Both are convex on the trapezoid $.36\le b\le.5,\ .125\le x\le.35(1-b)$. Indeed
$6.5t-4\sqrt{xt}$ is jointly convex and increasing in $t$ on this range of $x,t$, since
$x\le.224$ and $t\ge.085$. Thus we can compose it with $t=g_0(b)$.

Both bounds are strictly negative at the four vertices. For clarity, for $x=.125,.224,.175$
respectively one can bound $g_0(x)$ above by $.418,.278,.339$ and $\Phi$ at these upper bounds
by $.171,.279,.226$. In the second expression use $g_0(.36)=.16$ and $g_0(.5)\le.086$.
Substitution and squaring give strict negativity even with these rational bounds.

\textbf{For $b>.5$}, put $\Delta=1-b$ and $R_0(t)=1-t-\Phi(t)$. Using $M(c,d)\le\Phi(d)$, it
suffices to show
\[
 R_0(d)+\max(8\sqrt{ac},4(\Delta-d))-7c\ge .75\Delta .
\]
Here $c\le g_0(b)\le .172\Delta$ since $g_0(b)/\Delta=(1-\sqrt b)/(1+\sqrt b)$ for $b<1$. The
maximum minus $7c$ is nonnegative since $a\ge c$. Also $R_0$ is concave with
$R_0(0)=R_0(1)=0$, $R_0(.25)>.375$ and $R_0(.5)=.375$. If $d\le\Delta/2$, the maximum minus
$7c$ alone is at least $(2-7\cdot.172)\Delta$. If $\Delta/2\le d\le b$, use
$R_0(\Delta/2)\ge.75\Delta$ and $R_0(b)\ge.75\Delta$, then concavity once more. For $.5<b<1$
the first endpoint bound is strict by $R_0(.25)>.375$, and the second by strict convexity of
$\Phi$ (the maximum of two strictly convex functions). This proves \localeq{eq:cutoff}. Together \localeq{eq:charge} and
\localeq{eq:cutoff} give \eqref{eq:strong}.

\subsection*{Two ordinary pairs}

If either section is strong, \localeq{eq:strong} applies after interchange if necessary. If both are weak we show
\begin{equation}\label{eq:weak}
 Z+M(a,b)+M(c,d)+4\min(M(a,b),M(c,d))\le0.
\end{equation}
The left side is nondecreasing in both $M$ values, so \localeq{eq:weak} implies \localeq{eq:cross} by \eqref{eq:weights}. By symmetry
take $a\le c$. We have $a\le\Phi(b)\le\Phi(a)$ and $c\le\Phi(c)$, hence $a,c\le .28$ since
$\Phi(.28)<.28$.

Section~\ref{sec:comparisons} proves \localeq{eq:weak} by convexity on a few polytopes. We use two different upper bounds on
$M$ there, corresponding to the two terms in the definition of $H$.

\subsection*{One exceptional pair}

Suppose exactly one pair is exceptional. By interchanging the sections, take $(a,d)$
exceptional, with $e=.5-a-d$. For either family in an exceptional pair, \eqref{eq:exceptional} gives
$h\le3.15\cdot.00875$, so $J_0(h)\le.25+2.34h\le.315$. On $[0,.315]$ we have
$D(y)=\tfrac12[y-.285]_+$, so
\begin{equation}\label{eq:star-charge}
 m\le \tfrac12[2.34h(F)-.035]_+ .
\end{equation}
This uses just the exceptional pair containing $F$, so it also holds when both pairs are exceptional.

If $b>.345$, then $\Phi(a)\le\Phi(.222)<.345<b$ forces $a>\Phi(b)$, so \eqref{eq:strong} applies. Otherwise
$.222\le a\le b\le.345$ by \localeq{eq:exceptional}, nesting and the case assumption. Since also
$c\le d\le.270$, the ordinary pair $(b,c)$ satisfies
\[
 c\le Q(b):=\max\left(T_0(b),\frac{g_0(b)}{1+.14b}\right).
\]
These are the two bounds from \eqref{eq:ordinary} and the inequality preceding its derivation, depending on
which member is larger. The function $Q$ is decreasing and convex, using again that products
of nonnegative decreasing convex functions are convex. Thus $S(b)=5b+K(Q(b))$ is convex. Using
$m'\le D(\Phi(c))$ and $Z\le 7(a+c)+5(b+d)-6$ gives
\[
 Z+m+m'+4\min(m,m')\le 2a+5(m-e)+S(b)-3.5 .
\]

We have $S(.222)<3.01$ and $S(.23), S(.345)<3$. For an elementary check, the respective upper
bounds on $Q$ are $.2713,.2624,.1648$ by squaring, and $\Phi$ at these three upper bounds is
at most $.286,.296,.428$ respectively by the cubic tests
in Section~\ref{sec:comparisons}. Use monotonicity of $K$
and linear interpolation. Hence $S<3.01$ throughout, and $S<3$ for $b\ge.23$.

If $m>0$ then \localeq{eq:star-charge} and \localeq{eq:exceptional} give
\[
 2a+5(m-e)\le
 2a-5e+\tfrac52\left(2.34\left(1.825\delta+(.5-e-2a)/4\right)-.035\right)<.482.
\]
Indeed the expression decreases in $a,e$. Substitute $a=.222$ and $e=.9\delta$, then
$\delta=.00875$ since its remaining coefficient is positive. If $m=0$, we have
$2a-5e=.5+a-d-6e\le.5$ by \localeq{eq:exceptional}, and even $2a-5e\le.46$ for $b\le.23$. Combining the bounds
proves \localeq{eq:cross} strictly in this case.

\subsection*{Two exceptional pairs}

Use subscripts $0,1$ for the data in \eqref{eq:exceptional} on $(a,d),(b,c)$ respectively. Let
$\sigma=\delta_0+\delta_1$, $p=b-a$, $q=d-c$. Both $p,q$ are nonnegative, and
\[
 Z\le7(a+c)+5(b+d)-6=-6(e_0+e_1)-p-q\le -5.4\sigma-p-q .
\]
Since $4\delta_0\le.035$ and $h(F)\le3.15\delta_0$, \eqref{eq:star-charge} gives
\[
 m\le\tfrac12(2.34\cdot3.15-4)\delta_0\le1.7\delta_0.
\]
Similarly $m'\le1.7\delta_1$. Hence $m+m'+4\min(m,m')\le3(m+m')\le5.1\sigma$. This proves \localeq{eq:cross}
in the final case, subject only to the numerical checks specified next.

\section{The endpoint and vertex comparisons}\label{sec:comparisons}

We finish the proof using convexity. The arithmetic consists of comparisons of rational
numbers. We include the bounds and the vertex lists or rules for obtaining them, so none of
the calculations requires a search for an extremum.

\subsection*{Algebraic upper bounds}

For $x,z\in[0,1]$ the following are exact tests.
\[
\begin{array}{ll}
 g_0(x)\le z &(1+x-z)^2\le4x,\\
 T_0(x)\le z &(1-x+(1-.14x)z)^2\le4z,\\
 Q(x)\le z &T_0(x)\le z\ \text{and}\ (1+x-(1+.14x)z)^2\le4x,\\
 \Phi(x)\le z &(1+2x-z)^3\le27x^2\ \text{and}\ (1+2z-x)^3\le27z^2.
\end{array}
\]
For the second line use $g_0(z)\le x(1+.14z)$, the reverse of the inequality solved in \eqref{eq:ordinary}.
The last line says $P(x)\le z$ and $P(z)\le x$.

For \eqref{eq:endpoints} the entries in the
next display are in units of $10^{-4}$. Use $t$ as an upper bound
for $T(b)$, taking the larger right limit at $.375$, and $z$ as an upper bound for $\Phi(t)$.
\[
\begin{array}{c|rrrrrrr}
 b&2700&2850&3150&3500&3750&4500&10000\\
 t&2231&2101&1862&1614&1503&1084&0\\
 z&3427&3600&3942&4335&4526&5348&10000
\end{array}
\]
By linear interpolation $12b-6+5t+\max(1,7t+D(z))\le7D(b)$ in each column, strictly except at
$b=1$. This suffices by monotonicity of $K$.

\subsection*{Two weak sections with $c\ge.17$}

We turn to \eqref{eq:weak}, always taking $a\le c\le.28$. Two convex majorants will allow us to use the
two parts of the definition of $H$ separately. Put
\[
 \begin{aligned}
 h_*(x)&=\max(.285,\Phi(x)),\\
 U(x,y)&=\left[D(h_*(x))-\tfrac27(h_*(x)-\Phi(y))\right]_+,\\
 V(x,y)&=\left[\Phi(y)-.35(1-\Phi(x))\right]_+ .
 \end{aligned}
\]
For $x\le y$ we have $M(x,y)\le U(x,y)$, since $M$ vanishes if $\Phi(x)\le .285$. Also
$M(x,y)\le V(x,y)$ for $x\ge.125$, since then $\Phi(x)\le.5$. Both majorants are jointly
convex on the whole square. For $U$ this uses convexity and monotonicity of $D(t)-2t/7$ for
$t\ge.285$.

The function
\[
 R(A,B)=\max_{\substack{x\in\{0,A\}\\y\in\{0,B\}}}
 \big(7x+5y+U(x,y)\big)
\]
is jointly convex. It is nondecreasing in each argument since the same maximum is obtained
over the whole rectangle by convexity. We have $b\le g_0(c)\le g_0(.17)<.346$, so the ordinary
pair $(b,c)$ gives $b\le Q(c)$. Similarly $a\le Q(d)$ if $d\le.375$, and always $a\le g_0(d)$.

If $A\ge a$ and $0\le\alpha\le1$, the left side of \localeq{eq:weak} is at most
\begin{equation}\label{eq:polygons}
 7c+5d-6+R(A,Q(c))+5\big(\alpha U(c,d)+(1-\alpha)V(c,d)\big).
\end{equation}
Indeed use $Z\le7(a+c)+5(b+d)-6$ and $\min(M(a,b),M(c,d))\le M(c,d)$. Each of
$A=c,Q(d),g_0(d)$ makes \localeq{eq:polygons} convex in $c,d$.

Here are the polygons on which we use these estimates.

\begin{itemize}
\item For $.17\le c\le.20$ we have $c\le d\le\Phi(c)$, so we may use as upper boundary the
line from $(.17,.42)$ to $(.20,.375)$ by convexity. Cut at $c+d=.5$ and $d=.375$ to get the
first three rows below, in order of increasing $d$.
\item For $.20\le c\le.28$ use the line from $(.20,.375)$ to $(.28,.28)$ in the same way and
cut at $c+d=.492$.
\end{itemize}

The last column gives a strict upper bound
for \localeq{eq:polygons} at every indicated vertex.
\[
\begin{array}{cc|l|r}
 A&\alpha &(c,d)&\text{bound}\\ \hline
 c&1/2 &(.17,.17),(.17,.33),(.2,.2),(.2,.3)&-.006\\
 Q(d)&1/4 &(.17,.33),(.17,.375),(.2,.3),(.2,.375)&-.009\\
 g_0(d)&0 &(.17,.375),(.17,.42),(.2,.375)&-.012\\
 c&1 &(.2,.2),(.2,.292),(.246,.246)&-.010\\
 Q(d)&1 &(.2,.292),(.2,.375),(.246,.246),(.28,.28)&-.012
\end{array}
\]
To check the table, replace $Q$ and $g_0$ in the arguments of $R$ by their least upper bounds
in multiples of $10^{-4}$, then do the same for each $\Phi$ in $U,V$, using the tests above.
Both replacements give upper bounds by the stated monotonicities. Here are all the rounded
values needed, in units of $10^{-4}$. The rows $p,q,r$ give upper bounds for
$\Phi(t),Q(t),\Phi(q)$ respectively, using $g_0(t)$ in place of $Q(t)$ in the last two
columns. The argument of $\Phi$ in the last row is the rounded number $q$, since the arguments
of $R$ were enlarged first.
\[
\begin{array}{c|rrrrrrrr|rr}
 t&1700&2000&2460&2800&2920&3000&3300&3750&3750&4200\\
 p&4194&3741&3142&2763&2653&2582&2331&1994&1994&1697\\
 q&3374&2973&2456&2144&2043&1978&1752&1455&1503&1239\\
 r&2272&2606&3147&3542&3680&3772&4111&4611&4526&5023
\end{array}
\]
For example, in the first row of the vertex table at $(.2,.3)$
use $Q(.2)\le.2973$ and bounds
$.3741,.2582,.2606$ for $\Phi$ at $.2,.3,.2973$ respectively. The four corners give
$R\le2.91818$, while $U(.2,.3)\le.030986$ and $V(.2,.3)\le.039135$. Thus \eqref{eq:polygons} is at most
$-3.1+2.91818+2.5(.030986+.039135)<-.006$.

\subsection*{Two weak sections with $c\le.17$}

Here we use only $b\le g_0(c)$, $d\le\Phi(c)$, nesting and $a\le c$. The square-root term has
a useful linear bound since $\sqrt{ac}\ge a$. Consequently
\[
 Z\le 7c-a+b+d-2-4[1-2a-b-d]_+ .
\]
Define $B(c),E(c)$ by linear interpolation through
\[
 \begin{array}{c|rrrr}
 c&0&.0625&.125&.17\\
 B&1&.5625&.418&.346\\
 E&1&.6835&.5&.42
 \end{array}
\]
so $g_0(c)\le B(c)$ and $\Phi(c)\le E(c)$ by convexity and the endpoint tests. Treat the three
intervals in this display separately. On each one we work in the polytope
\[
 0\le a\le c,\qquad a\le b\le B(c),\qquad c\le d\le E(c).
\]
Put $p=2a+b$. Split the polytope by the two planes $p+d=1$ and $W=0$, with the following
choices of $W,\gamma,\theta$.
\[
\begin{array}{c|cc|cc}
 &W&\gamma &\theta\ (W\ge0)&\theta\ (W\le0)\\ \hline
 0\le c\le .125 &d+2c-p&.25&1&5\\
 .125\le c\le .17 &d-.25&.35&1&3
\end{array}
\]
The purpose of $W$ is to choose how to bound the minimum in \eqref{eq:weak}. Any $1\le\theta\le5$ gives
$u+v+4\min(u,v)\le\theta u+(6-\theta)v$. The choice of $\gamma$ uses $\Phi(c)\le.5$ in the
second row. Thus the following is an upper bound for the left side of \localeq{eq:weak}.
\begin{equation}\label{eq:slabs}
 \begin{aligned}
 &7c-a+b+d-2-4[1-p-d]_+\\
 &\quad+\theta[\Phi(b)-.25(1-\Phi(a))]_+
 +(6-\theta)[\Phi(d)-\gamma(1-\Phi(c))]_+ .
 \end{aligned}
\end{equation}
On each piece the first line is affine and the second convex. It suffices to evaluate \localeq{eq:slabs} at
the vertices. We detail this short computation next.

\textbf{Listing the vertices.} At any fixed $c$ the uncut region has the eight corners given by
\[
 a=0\ \text{or}\ c,\qquad b=a\ \text{or}\ B(c),\qquad d=c\ \text{or}\ E(c)
\]
with repeats allowed. Its edges join the corners differing in just one of the three
choices. At an endpoint of an interval of $c$, take the corners and add the intersections of
either cutting plane with these edges, omitting edges contained in that plane. For
intersections with both planes, in the first two intervals we have $p=.5+c,\ d=.5-c$. Take the
endpoints of
\[
 \max(0,(p-B(c))/2)\le a\le\min(c,p/3),\qquad b=p-2a.
\]
For the last interval both planes would require $p=.75$, impossible since $p\le B(c)+2c<.75$.
This list is exhaustive at the endpoints of $c$, since a vertex using just one cutting plane
must lie on an original edge or be an original corner. With both planes active it must be an
endpoint of the resulting segment.

In the interior of an interval of $c$ a vertex using just one cut must be a moving corner
meeting that plane in an isolated point. Indeed, three independent original equalities are
needed and the three pairs of original bounds have distinct endpoints for each variable. At a
corner $p$ is one of $0,3c,B(c),B(c)+2c$ and $d$ is $c$ or $E(c)$. Substituting these choices,
the only isolated interior crossing is $B(c)+E(c)=1$, at $c=7/64$ in the second interval, with
$a=0$. With both cuts active the segment above can acquire an interior vertex only at a change
of endpoint formula or feasibility. Here $c<.5-c<E(c)$ and $p/3>c$ for $0<c\le.125$. The
possible changes are $B(c)=.5+c$ and $B(c)+c=.5$. The first holds only at the interval
endpoint $1/16$ and the second never holds. This accounts for all the vertices.

\textbf{Evaluating the vertices.} To use only rational arithmetic replace $\Phi$ throughout
\eqref{eq:slabs} by the linear interpolant in this display. As before the entries are in units of
$10^{-4}$. The upper bound follows from the cubic tests and convexity.
\[
\begin{array}{c|rrrrrrrrrr}
 x&0&625&1250&1700&2500&3150&3750&4180&5625&10000\\
 \text{bound}&10000&6530&5000&4200&3100&2460&2000&1710&970&0
\end{array}
\]
For each group the following table gives the number of distinct points and an upper bound on
\localeq{eq:slabs} by substitution. Count a point in the first applicable column, and at $W=0$ use both
choices of $\theta$. The first two intervals share the same rule at $1/16$.
\[
\begin{array}{c|c|ccc}
 \gamma &c&\text{corners}&\text{on edges}&\text{both cuts}\\ \hline
 .25&0&(4,0)&-& (1,-.225)\\
 .25&1/16&(8,-.219)&(6,-.003)&(1,-.304)\\
 .25&7/64&(1,-.081)&-&-\\
 .25&1/8&(8,-.265)&(6,-.113)&(2,-.001)\\
 .35&1/8&(8,-.286)&(7,-.133)&-\\
 .35&.17&(8,-.136)&(7,-.022)&-
\end{array}
\]
Here are the two closest nonzero comparisons. At $(a,b,c,d)=(0,9/16,1/16,7/16)$ both cuts are
active and the point is on an original edge. The interpolant at $7/16$ is at most $.161014$.
The two positive parts are bounded by $.097$ and $.161014-.25(1-.653)=.074264$. Thus \localeq{eq:slabs} is
at most $-.5625+5\cdot.097+.074264<-.003$ for either choice of $\theta$.

The other comes from both cuts at $c=1/8$, with $a=.1035,\ b=.418,\ d=.375$. The interpolant
at $a$ is $.552632$, giving the two positive parts $.059158$ and $.075$. The larger result is
$-.4355+.059158+{5\cdot.075=-.001342}$.

This proves \eqref{eq:weak}, with strict inequality when $c>0$ since any convex combination giving such a
point uses a vertex with $c>0$. If $c=0$, then $a=0$ and \localeq{eq:slabs} with the actual $\Phi$ is
strictly convex in $b,d$ on each piece, by strict convexity of $\Phi$ and positivity of the
two coefficients. Indeed, applying the decreasing inverse $P^{-1}$ to the strict chord
inequality for $P$ reverses it and gives strict convexity of $P^{-1}$, hence also of
$\Phi=\max(P,P^{-1})$. Thus equality is confined to the four corners $b,d\in\{0,1\}$. This
completes Lemma~\ref{lem:sections}~and~Theorem~\ref{thm:nested}.\qed

\section{Equality}\label{sec:equality}

\begin{theorem}[Equality cases]\label{thm:equality}
Under the hypotheses of Theorem~\ref{thm:nested}, equality holds in \eqref{eq:nested} if and only if
$A=\varnothing$ and $B=2^J$, or $A=B=Q_I$ for a doubling edge $I\subseteq J$.
In particular, every maximum sum-intersecting family on $[n]$ for $n\ge2$ is a doubling star.
\end{theorem}

\noindent\emph{Proof.} Both examples give equality directly. A doubling star is cross
because no sum-free mask contains its defining pair.

We first determine the restrictions imposed by equality in \eqref{eq:cross} for the assignment \localeq{eq:weights}. In \localeq{eq:endpoints}
all endpoint comparisons are strict except at $1$, so \localeq{eq:charge} is strict when $b<1$. The estimates
in \eqref{eq:cutoff} are strict for $b<1$ as well. Thus in the strong case treated by \localeq{eq:strong}, equality in \localeq{eq:cross}
requires $b=1$. This forces $c=0$, $d<1$ and $w=a$. Now $Z=7a-1+d$ and $m'\le\Phi(d)$, so
$d+\Phi(d)\ge1$. Strict concavity of $R_0$ forces $d=0$.

For ordinary weak sections the equality analysis in Section~\ref{sec:comparisons} gives $a=c=0$, $b,d\in\{0,1\}$.
For just one exceptional pair, the direct estimate is strict. If instead \localeq{eq:strong} was used with
$(a,d)$ exceptional, equality would require $d=0$, contradicting $d\ge.222$. For two
exceptional pairs the final bounds in Section~\ref{sec:weights} are strict if $\sigma>0$ or $p+q>0$. Thus
equality requires $\delta_0=\delta_1=0$ and $p=q=0$. By Lemma~\ref{lem:stability} the two projection rectangles
for each cross pair are exact, with the projections equal to the corresponding coordinate
families. Reflecting the second rectangle gives the same doubling star as the first. Nesting
therefore makes all four families the same star.

We now induct on $|J|$, with the empty ground set immediate. Equality in \localeq{eq:nested} forces both
families to be up-sets, since any strict enlargement by taking upward closures makes the
inequality strictly harder. Use the notation of Section~\ref{sec:nested}. Equality must hold in each
application of \localeq{eq:cross} and in \eqref{eq:levels}, by nonnegativity of all slacks. Hence each section at $r$ has
one of three forms. To evaluate \localeq{eq:weights}, note that $\lambda(\varnothing)=1$ and $\lambda(2^L)=0$,
while $\lambda(Q_I)\le1/4$ by Lemma~\ref{lem:star}. In particular $D(\lambda(Q_I))=0$.

\begin{itemize}
\item If $B_r$ is empty then $A_r$ is empty and $(w_r,m_r)=(0,1)$.
\item If $B_r=2^L$ then $(w_r,m_r)=(\mu(A_r),0)$.
\item Otherwise $A_r=B_r$ is a doubling star and $(w_r,m_r)=(0,0)$.
\end{itemize}

For $0<t<1$ the first and second level families from Section~\ref{sec:nested} are respectively
\[
 \mathcal A_t=\{r\subseteq K:w_r>t\},\qquad
 \mathcal B_t=\{r\subseteq K:m_r\le t\}=\{r\subseteq K:B_r\ne\varnothing\}.
\]
Since $\mathcal B_t$ is fixed, the right side of \localeq{eq:nested} for these families is constant.
Equality in \localeq{eq:levels} means that the nonnegative slack in \localeq{eq:nested} integrates to zero.
Thus $7\mu(\mathcal A_t)$ equals this constant almost everywhere. The size of
$\mathcal A_t$ is a nonincreasing, right-continuous step function, so it is constant
throughout $0<t<1$. Any $w_r$ strictly between zero and one would cause a drop at
$t=w_r$. Hence every $w_r$ is zero or one.

Both level families are therefore fixed and attain equality in \localeq{eq:nested}. By induction on $K$
they are either identical doubling stars or the empty and full families, respectively.
In the first case every nonempty $B_r$ has $w_r=1$, hence $A_r=B_r=2^L$, giving
the same star on $J$.

In the second case every $B_r$ is nonempty and $w_r=0$ everywhere. In particular
$A_K$ cannot be the full cube, since then $B_K=2^L$ and $w_K=1$. If some section
is a star, then $A_K$ contains that star because $A$ is an up-set. Thus
$0<\mu(A_K)<1$, ruling out $B_K=2^L$ since that would give $w_K=\mu(A_K)>0$.
The section at $K$ must therefore be a star. Every $B_r$ is a nonempty subfamily
of $B_K$, so all sections must be this same star, since all stars have the same size.
If there is no star section then every $B_r$ is full and $\mu(A_r)=w_r=0$, giving
$A=\varnothing$ and $B=2^J$. Restoring the common power of three preserves doubling edges.
This~proves~Theorem~\ref{thm:equality}.\qed

\section{Formal verification}\label{sec:formal}

The file \texttt{BergerMani.lean}, available with this preprint on
\href{https://zenodo.org/records/25429112}{Zenodo}, formalizes the upper bound in Lean 4~\cite{LU}
with Mathlib~\cite{M}. The theorem \texttt{BM.nested\_bound} proves \eqref{eq:nested} for an injective
labeling of a finite type by positive integers. Theorem \texttt{BM.bound} gives the
\hyperref[cor:quarter]{corollary} for arbitrary finite $J$, and \texttt{BM.interval}
specializes it to $[n]$. The classification in Theorem~\ref{thm:equality} and the strict inequalities
needed only for that classification have not been formalized.

The following correspondences explain the main differences between the arguments.

\begin{itemize}
\item \textbf{Induction.} \texttt{BM.Cross} uses the half-open masks of Section~\ref{sec:nested} at
parameters $p/(3m)$, with $m>0$. The induction in \texttt{BM.nested} is on the sum of the
labels, so division by three is itself a recursive step. The level-set integral is a finite
sum over consecutive values of the weights. The section rule (\texttt{BM.section\_rule})
bounds the actual sum of the two costs, using \eqref{eq:overlap} internally. In the formal version of \eqref{eq:link},
the two pairs of families may use different partitions.
\item \textbf{Local estimates.} \texttt{BM.Link.fit} reduces directly to three biased bits and
analyzes the possible supports without preliminary compression. The projection lemmas use
nonnegative entropy deficits to select a single mask covering enough weight. For Lemma~\ref{lem:star},
\texttt{BM.Link.star} proves the consequence $\mu(W)\le.25+2.34h$ for a specified pair with
missing measure $h\le.028$. This is the estimate used in \eqref{eq:star-charge}. For \eqref{eq:color}, \texttt{BM.rho\_calc}
counts on a grid with $m$ divisible by the relevant label products. The proof of
\texttt{BM.Valid.stability} uses the fair resampling of \eqref{eq:resampling}--\eqref{eq:coefficient}, implemented by swapping bits
between independent copies.
\item \textbf{Weights and arithmetic.} \texttt{BM.cap} is the maximum defining $\lambda$. Lean
expresses curve bounds by polynomial inequalities and combines the cases in
\texttt{BM.numerical}. For \eqref{eq:polygons}, \texttt{BM.weak\_large} uses the five polygons. For \eqref{eq:slabs},
\texttt{BM.weak\_small} starts with the convex hull of the corners at the two ends of each
interval. It clips this hull twice in homogeneous coordinates, retaining intersections along
all segments joining generators on opposite sides of a cut. This includes redundant points and
avoids relying on the vertex enumeration in Section~\ref{sec:comparisons}. The kernel evaluates the resulting
integer comparisons.
\end{itemize}

To reproduce the check, place this file in the root of a Mathlib checkout~\cite{M4}
at tag \texttt{v4.33.1} with its pinned Lean toolchain (4.33.1).
\begin{quote}
Run \texttt{lake exe cache get} and then \texttt{lake env lean BergerMani.lean}.
\end{quote}
\noindent The three \texttt{\#print axioms}
reports list only \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}.

\newpage
\section*{Acknowledgments}

The author used AI assistants to discover the proof, develop and debug the Lean formalization,
and draft and revise the manuscript. The author takes responsibility for the mathematical
claims and the formalization.

\end{document}